\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\anti}{@}
\newcommand{\sk}{\ominus}
\newcommand{\ev}{\mathrm e}
\newcommand{\od}{\mathrm o}
\newcommand{\Od}{N_{\mathrm o}}
\newcommand{\Ev}{N_{\mathrm e}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\begin{document}
\title{Entangled threads of snow leopard permutations: a proof of a conjecture of Egge and Rubin}
\hypersetup{pdftitle={Entangled threads of snow leopard permutations: a proof of a conjecture of Egge and Rubin},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 26 December 2026}
\maketitle
\begin{abstract}
A snow leopard permutation of odd length induces a permutation on its even entries and a permutation on its odd entries, called its even thread and its odd thread. Two threads are entangled if they come from the same snow leopard permutation. Egge and Rubin conjectured that the number of odd threads entangled with a given even thread, and the number of even threads entangled with a given odd thread, are products of Motzkin numbers. We prove this conjecture and give an explicit recursive formula for these numbers. The proof is formalized in Lean~4.
\end{abstract}

\section{Introduction}
Snow leopard permutations were introduced by Caffrey, Egge, Michel, Rubin, and Ver Steegh \cite{cemrv} as the anti-Baxter permutations that are compatible with the doubly alternating Baxter permutations. We only need their recursive description. For permutations $\pi$ and $\sigma$ let $\pi\oplus\sigma$ be the direct sum and $\pi\sk\sigma$ the skew sum, in which all entries of $\pi$ are greater than all entries of $\sigma$. Let $c(\pi)$ be the complement of $\pi$. As in \cite{er}, $\emptyset$ is the permutation of length $0$, and there is an \emph{antipermutation} $\anti$ of length $-1$ with $c(\anti)=\anti$ and $1\oplus\anti=\anti\oplus1=1\sk\anti=\anti\sk1=\emptyset$. In this note, \emph{snow leopard permutation} always means a snow leopard permutation of odd length, and $\anti$ is one of them. By \cite[Corollary~3.3]{er}, which is a result of \cite{cemrv}, a permutation $\pi$ of odd positive length is a snow leopard permutation if and only if
\begin{equation}\label{eq:rec}
 \pi=(1\oplus c(\pi_1)\oplus1)\sk1\sk(1\oplus c(\pi_2)\oplus1)\sk1\sk\cdots\sk1\sk(1\oplus c(\pi_k)\oplus1)
\end{equation}
for snow leopard permutations $\pi_1,\dots,\pi_k$ with $k\ge1$. The sequence $\pi_1,\dots,\pi_k$ is determined by $\pi$.

Snow leopard permutations preserve parity: $\pi(j)$ is even if and only if $j$ is even. Let $\pi^\ev$ and $\pi^\od$ be the permutations that $\pi$ induces on its even and on its odd entries, and let $\anti^\ev=\anti$ and $\anti^\od=\emptyset$. The permutations $\pi^\ev$ are the \emph{even threads}, and the permutations $\pi^\od$ are the \emph{odd threads}. An even thread $\alpha$ and an odd thread $\beta$ are \emph{entangled} if there is a snow leopard permutation $\pi$ with $\pi^\ev=\alpha$ and $\pi^\od=\beta$. Let $\Od(\alpha)$ be the number of odd threads entangled with $\alpha$, and let $\Ev(\beta)$ be the number of even threads entangled with $\beta$. Let $M_n$ be the Motzkin numbers, $(M_0,M_1,\dots)=(1,1,2,4,9,21,51,\dots)$. Egge and Rubin computed $\Ev(\beta)$ for the skew sums of increasing permutations \cite[Corollary~5.4]{er} and $\Od(\alpha)$ for the decreasing permutations and, more generally, for the direct sums of at least two decreasing permutations \cite[Theorem~5.1 and Corollary~5.7]{er} (the formula in Corollary~5.7 is stated also for one summand, but there Theorem~5.1 applies), and conjectured the following \cite[Conjecture~5.8]{er}.

\begin{theorem}\label{thm:main}
For every even thread $\alpha$ and every odd thread $\beta$, the numbers $\Od(\alpha)$ and $\Ev(\beta)$ are products of Motzkin numbers.
\end{theorem}

This is a restriction, since for example $3$, $5$, $6$, and $7$ are not products of Motzkin numbers. We prove a formula. A nonempty permutation is \emph{skew-indecomposable} if it is not a skew sum of two nonempty permutations. Every permutation $\alpha\neq\anti$ is in a unique way a skew sum of skew-indecomposable permutations, its \emph{parts}.

\begin{theorem}\label{thm:formula}
\textup{(a)} Let $\beta$ be an odd thread. Its parts have the form $1\oplus c(\alpha_i)\oplus1$ with unique even threads $\alpha_1,\dots,\alpha_k$, and $\Ev(\beta)=\prod_{i=1}^k\Od(\alpha_i)$.

\textup{(b)} We have $\Od(\anti)=1$. Let $\alpha\ne\anti$ be an even thread with $r$ parts, and let $\gamma_1,\dots,\gamma_m$ be the parts of $\alpha$ of length at least $2$. Then $c(\gamma_1),\dots,c(\gamma_m)$ are odd threads, $2m\le r+1$, and
\[
 \Od(\alpha)=M_{r+1-2m}\prod_{j=1}^m\Ev(c(\gamma_j)).
\]
\end{theorem}

Theorem~\ref{thm:main} follows by induction on the length: the threads $\alpha_i$ in (a) are shorter than $\beta$, and the thread $c(\gamma_j)$ in (b) is not longer than $\alpha$. The products can be empty: $\Ev(\emptyset)=1$.

\begin{example}
If $\alpha$ is the decreasing permutation of length $n$, then $r=n$ and $m=0$, and $\Od(\alpha)=M_{n+1}$. This is the number in \cite[Theorem~5.1(ii)]{er}. If $\alpha=12$, then $r=m=1$ and $c(\alpha)=21$, and so $\Od(12)=M_0\cdot\Ev(21)=M_0\cdot\Od(\anti)^2=1$. For $\alpha=4312$ we have $r=3$ and $m=1$, and so $\Od(4312)=M_2=2$.
\end{example}

\section{Proof}\label{sec:proof}
A snow leopard permutation $\pi$ preserves parity, and so it is determined by $\pi^\ev$ and $\pi^\od$. Therefore $\Od(\alpha)$ is the number of snow leopard permutations $\pi$ with $\pi^\ev=\alpha$, and $\Ev(\beta)$ is the number of those with $\pi^\od=\beta$. For $\pi$ as in \eqref{eq:rec}, we get, as in the proof of \cite[Theorem~3.8]{er},
\begin{align}
 \pi^\od&=(1\oplus c(\pi_1^\ev)\oplus1)\sk\cdots\sk(1\oplus c(\pi_k^\ev)\oplus1),\label{eq:odd}\\
 \pi^\ev&=c(\pi_1^\od)\sk1\sk c(\pi_2^\od)\sk1\sk\cdots\sk1\sk c(\pi_k^\od).\label{eq:even}
\end{align}

\begin{proof}[Proof of Theorem~\ref{thm:formula}\textup{(a)}]
A permutation of the form $1\oplus c(\alpha)\oplus1$ is skew-indecomposable, because it is $1$ or starts with its smallest entry. It determines $\alpha$. So by \eqref{eq:odd} the parts of $\beta=\pi^\od$ determine $k$ and the even threads $\pi_1^\ev,\dots,\pi_k^\ev$, and every $\pi_i$ can be chosen independently in $\Od(\pi_i^\ev)$ ways.
\end{proof}

For (b), let $\pi\ne\anti$ be a snow leopard permutation as in \eqref{eq:rec}. We consider the number of parts of $\pi_i^\od$. By \eqref{eq:odd}, it is the number of blocks of $\pi_i$. There are four cases.
\begin{itemize}
\item If $\pi_i=\anti$, then $c(\pi_i^\od)=\emptyset$.
\item If $\pi_i=1$, then $c(\pi_i^\od)=1$.
\item If $\pi_i=1\oplus c(\pi')\oplus1$ with $\pi'\ne\anti$, then $c(\pi_i^\od)=1\sk\pi'^\ev\sk1$.
\item If $\pi_i$ has at least two blocks, then $\pi_i^\od$ is a skew sum of two nonempty permutations. So $c(\pi_i^\od)$ is a direct sum of two nonempty permutations, and it is skew-indecomposable and has length at least $2$.
\end{itemize}
We define a path $L(\pi)=S(\pi_1)\cdots S(\pi_k)$. The steps are the up step $U$, the down step $D$, the level step $F$ of length $1$, and the level step $T$ of length $2$. In the four cases, $S(\pi_i)$ is $F$, $UD$, $U\,L(\pi')\,D$, and $T$, respectively. So $L(\pi)$ is a nonempty path from height $0$ to height $0$ that never goes below height $0$.

\begin{lemma}\label{lem:path}
Let $\pi\neq\anti$, and let $\alpha=\pi^\ev$ have $r$ parts. Then $L(\pi)$ has length $r+1$. The $j$-th part of $\alpha$ has length at least $2$ if and only if the point with horizontal coordinate $j$ is the midpoint of a step $T$ of $L(\pi)$.
\end{lemma}
\begin{proof}
We use induction on the length of $\pi$. The statement for $S(\pi_i)$ is: its length is the number of parts of $c(\pi_i^\od)$ plus one, and the $j$-th part has length at least $2$ if and only if the point with coordinate $j$ is the midpoint of a step $T$. This is clear for $F$, $UD$, and $T$. For $U\,L(\pi')\,D$ it follows by induction, since the parts of $1\sk\pi'^\ev\sk1$ are $1$, the parts of $\pi'^\ev$, and $1$. By \eqref{eq:even}, the parts of $\alpha$ are the parts of the $c(\pi_i^\od)$ with an additional part $1$ between two consecutive ones. These additional parts correspond to the points where $S(\pi_i)$ ends and $S(\pi_{i+1})$ starts.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:formula}\textup{(b)}]
The only snow leopard permutation $\pi$ with $\pi^\ev=\anti$ is $\anti$, and so $\Od(\anti)=1$. Let $\alpha\ne\anti$ be an even thread, and let $J$ be the set of the indices of the parts $\gamma_1,\dots,\gamma_m$. If $\pi^\ev=\alpha$, then every part $\gamma_j$ comes from exactly one snow leopard permutation $\rho_j$ in the fourth case, at some level of the recursion, and $\rho_j^\od=c(\gamma_j)$. So $c(\gamma_j)$ is an odd thread. Conversely, every snow leopard permutation $\rho$ with $\rho^\od=c(\gamma_j)$ has at least two blocks, because $c(\gamma_j)$ has at least two parts.

We claim that $\pi\mapsto(L(\pi);\rho_1,\dots,\rho_m)$ is a bijection from the set of all $\pi$ with $\pi^\ev=\alpha$ to the set of all tuples in which $\rho_j$ is a snow leopard permutation with $\rho_j^\od=c(\gamma_j)$, and $L$ is a path of length $r+1$ with steps $U$, $D$, $F$, $T$ from height $0$ to height $0$ that never goes below height $0$ and whose steps $T$ have their midpoints exactly at the coordinates in $J$. By Lemma~\ref{lem:path}, the tuples have this form. Such a path is in a unique way a product of paths $F$, $T$, $UD$, and $U\,L'\,D$ with a nonempty path $L'$ of the same kind. So the path and the $\rho_j$ determine $\pi$ recursively, and by Lemma~\ref{lem:path} and \eqref{eq:even} the permutation $\pi$ that we get satisfies $\pi^\ev=\alpha$.

So $\Od(\alpha)$ is $\prod_j\Ev(c(\gamma_j))$ times the number of these paths. Since $\alpha$ is an even thread, there is at least one such path. So the steps $T$ at the prescribed places do not overlap, and $2m\le r+1$. If we delete the $m$ steps $T$, we get a Motzkin path of length $r+1-2m$. Conversely, let $j_1<\dots<j_m$ be the elements of $J$. If we insert the $i$-th step $T$ at the coordinate $j_i-1-2(i-1)$ of a Motzkin path of this length, for $i=1,\dots,m$, we get a path with the prescribed midpoints, and there is no other way. So the number of the paths is $M_{r+1-2m}$.
\end{proof}

\section{The formal proof}\label{sec:lean}
\begin{sloppypar}
Theorem~\ref{thm:main} is formalized in Lean~4. The files are in the commit \texttt{8ceea14b40f341ecd4eaa294ef8956fb76bc63a5} of the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. A permutation is a list of natural numbers, and the antipermutation is \texttt{none}. The main definitions and statements are as follows, with some symbols written in ASCII.
\end{sloppypar}
{\small
\begin{verbatim}
inductive IsSnow : Option (List Nat) -> Prop
  | anti : IsSnow none
  | mk {p q : Option (List Nat)} : IsSnow p -> IsSnow q ->
      IsSnow (some (glue (block p) q))

def Entangled (a : Option (List Nat)) (b : List Nat) : Prop :=
  exists p, IsSnow p /\ evenThread p = a /\ oddThread p = b

def IsMotzkinProduct (n : Nat) : Prop :=
  exists s : List Nat, n = (s.map motzkin).prod

theorem card_odd_threads (a : Option (List Nat))
    (h : exists b, Entangled a b) :
    IsMotzkinProduct {b | Entangled a b}.ncard

theorem card_even_threads (b : List Nat)
    (h : exists a, Entangled a b) :
    IsMotzkinProduct {a | Entangled a b}.ncard
\end{verbatim}
}
Here \texttt{block p} is $1\oplus c(p)\oplus1$ and \texttt{glue a q} is $a\sk1\sk q$, so \texttt{IsSnow} is the recursive description \cite[Theorem~3.1]{er} of the snow leopard permutations of odd length. We do not formalize its equivalence to the original definition, which is proved in \cite{cemrv}. The functions \texttt{evenThread} and \texttt{oddThread} select the even and the odd entries and standardize them. The number \texttt{motzkin n} is defined by the recursion for the number of paths with $n$ steps up, level, or down from height $0$ to height $0$ that never go below height $0$. If the set after \texttt{ncard} were infinite, \texttt{ncard} would be $0$, which is not a product of Motzkin numbers. So the theorems include the finiteness.

The two parts of Theorem~\ref{thm:formula} are \path{card_o_node} and \path{card_e_node} in \path{Proofs/SnowMain.lean}; they are stated for the binary trees that encode the recursion of \texttt{IsSnow}. The formal proof of (b) does not use the bijection above. It uses counting functions on words in the parts, with the convolution product, and shows that the solution of the recursion of Section~\ref{sec:proof} satisfies the step-by-step recursion for the paths (\path{Proofs/SnowSeries.lean}). The file \path{Proofs/Check/Snow.lean} checks \cite[Example~3.7]{er} and prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

We searched for earlier proofs on 25 December 2026 (arXiv, Zenodo, GitHub, and the web) and did not find any.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.


\begin{thebibliography}{9}
\bibitem{cemrv} B.~Caffrey, E.~S.~Egge, G.~Michel, K.~Rubin, and J.~Ver~Steegh, \emph{Domino tilings of Aztec diamonds, Baxter permutations, and snow leopard permutations}, Involve \textbf{8} (2015), no.~5, 833--858. \url{https://doi.org/10.2140/involve.2015.8.833}.
\bibitem{er} E.~S.~Egge and K.~Rubin, \emph{Snow leopard permutations and their even and odd threads}, Discrete Math.\ Theor.\ Comput.\ Sci.\ \textbf{18} (2016), no.~2, Paper No.~5. \href{https://arxiv.org/abs/1508.05310}{arXiv:1508.05310}.
\bibitem{lean} L.~de~Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming language}, in \emph{Automated Deduction, CADE 28}, Lecture Notes in Comput.\ Sci., vol.~12699, Springer, 2021, pp.~625--635. \url{https://doi.org/10.1007/978-3-030-79876-5_37}.
\bibitem{mathlib} The mathlib community, \emph{The Lean mathematical library}, in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)}, ACM, 2020, pp.~367--381. \url{https://doi.org/10.1145/3372885.3373824}; \href{https://arxiv.org/abs/1910.09336}{arXiv:1910.09336}.
\end{thebibliography}
\end{document}